\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=30mm,top=28mm,bottom=29mm,headheight=14pt,headsep=9mm,footskip=13mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs}
\usepackage{lmodern,microtype,xcolor,fancyhdr,hyperref}
\newcommand{\PaperAuthor}{Yanzhao Wang}
\newcommand{\PaperTitle}{When Does Interleaving Enlarge a Decoding List?}
\definecolor{ink}{HTML}{18354A}
\definecolor{teal}{HTML}{005E63}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},pdfsubject={Coding theory and list decoding},colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\F}{\mathbb F_q}
\newcommand{\LL}{\mathcal L}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\sect}[1]{\clearpage\section{#1}}
\newcommand{\subpage}[1]{\clearpage\subsection{#1}\markboth{#1}{}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\ind}{\mathbf 1}
\newcommand{\HH}{\mathcal H}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\bfseries\LARGE When Does Interleaving Enlarge\\[4pt] a Decoding List?\par}
\vspace{11pt}
{\large\PaperAuthor\par}
\vspace{5pt}
{\small December 24, 2026}
\end{center}
\begin{abstract}
An interleaved code uses several words of the same code and charges an error once per column. How large can its worst list become if every scalar list has size at most $L$? For minimum distance $d$ and radius $w<d$, put $t=\lfloor d/(d-w)\rfloor$. An integer potential on the decoding tree gives a weighted bound of $t^{\log_2 L}$ for $L\ge2$, independent of the width. For $L\ge3$ and $t\ge4$ we prove a uniform proportional gap from the tree bound at fixed $L$. At $t=4$ the largest list over arbitrary codes is $L^2/4+O(L)$, whereas the tree allows $L^2$. For linear codes the first possible growth, at $w=2d/3$, has a rigid form. Every list larger than the scalar maximum comes from a two-dimensional syndrome space and has exactly $\binom{q+1}{2}$ elements. We classify all attainable pairs of scalar and interleaved maxima at this radius and give a decoder using at most one full scalar list call with an errors-and-erasures decoder.
\end{abstract}

\section{Introduction}
Two scalar candidates can fit the same received word by spending their errors on different coordinates. Interleaving changes the accounting. Once a column is wrong, changing further entries in that column costs nothing. Each new row must still be a codeword. The question is how much these shared errors can increase the list size.

Here is a small example. The binary repetition code of length three has two scalar candidates at radius two for a suitable center. Use two rows and give the received array three distinct binary columns. Each column yields a constant array that agrees once. The list now has three elements. This is the earliest possible growth as a fraction of the minimum distance.

We study the problem at two levels. For arbitrary codes, we count how much distance remains at each branch of a decoding tree. We then ask when the branches can coexist in a single array. At the first growth threshold, linearity gives a different description. Every candidate is a linear choice of a sparse representative for each syndrome in one fixed space. This converts the list into an explicit family of pairs of directions.
\medskip

{\footnotesize\noindent\textit{MSC 2020.} 94B35, 94B05, 94B65.\quad
\textit{Keywords.} Interleaved codes, list decoding, Hamming codes, extremal combinatorics.\par}

\subpage{The list-size problem}
Let $C\subseteq\Sigma^N$ be a code with at least two words over a finite alphabet. Its minimum Hamming distance is $d$. For an integer $0\le w<d$, a width $B\ge1$ and a received array $Y\in\Sigma^{B\times N}$, write
\[
 E_X=\{j:X_{:,j}\ne Y_{:,j}\},\qquad
 \LL_B(Y)=\{X\in C^B:|E_X|\le w\},\qquad L_B=\max_Y|\LL_B(Y)|.
\]
Here $C^B$ consists of arrays with rows in $C$. Put $L=L_1$, $g=d-w$ and $t=\floor{d/g}$. Copying a scalar center and each candidate across the rows gives $L_B\ge L$. If $L=1$ then $L_B=1$ by rowwise uniqueness. Assume henceforth $L\ge2$. Let $\nu(j)$ count the ones in the binary expansion of $j$ and define
\[
 F_L(n)=\sum_{0\le j<n}(L-1)^{\nu(j)}.
\]
\begin{theorem}[List growth]\label{th:main}
For every center, including for nonlinear codes,
\begin{equation}\label{eq:mass}
 \sum_{X\in\LL_B(Y)} F_L\!\left(\floor{\frac{d-|E_X|}{g}}\right)
 \ \le\ F_L(t)\ \le\ t^{\log_2 L}.
\end{equation}
In particular $L_B\le F_L(t)$. For $L=2$, every code satisfies $L_B=\min(2^B,t)$. For $L\ge3$, equality in the cardinality bound is attainable over codes and widths exactly when $t=2$ or $3$. At $t=4$ the maximum over all codes, alphabets and widths with scalar maximum $L$ is $L^2/4+O(L)$.
\end{theorem}
The weighted upper bound also holds with a distance lower bound $d>w$ and a scalar list upper bound $L\ge2$. The equality claims use actual parameters. In particular $L_B=L$ for $w<2d/3$. Sections~\ref{sec:plane}--\ref{sec:pairs} give the exact linear-code classification at equality. Section~\ref{sec:algorithm} counts scalar decoder calls.

\lead{Prior bounds}
Gopalan, Guruswami and Raghavendra~\cite[Thm.~2.5]{GGR} give
$\binom{b+r}{r}L^r$ with $b=\ceil{w/g}$ and $r=\ceil{\log_2(d/g)}$. Their overview in \S2.3.2 also states $L^r$ without the binomial factor. We compare with their formal theorem. Our additions are the weighted integer inequality and the restrictions on its attainment by real codes. Their special bounds for binary linear codes may be stronger.

Arnon, Boneh and Fenzi~\cite[Lemma~2.10 and \S7]{ABF} ask about tightness under interleaving. They take $b=\floor{w/g}$. For $w\ge d/2$, both conventions give $b\ge1$, while $F_L(t)\le L^r$. Thus the displayed binomial bound cannot be met there. The optimal dependence for all $L,t$ remains open.

For example, at $d=4g$, $w=3g$ and $L=20$, the formal bound gives $10L^2=4000$, the tree gives $400$, and the two-partition argument below gives at most $144$. A construction gives $110$ with the same $d,w,L$ when $g=1$.

\sect{An integer potential for the decoding tree}\label{sec:tree}
The potential in~\eqref{eq:mass} counts an initial segment of the binary cube with weight $c=L-1$ per set bit. In this section abbreviate $F_L$ to $F$.
\begin{lemma}\label{lem:split}
For integers $a\ge b\ge0$, $F(a+b)\ge F(a)+cF(b)$.
\end{lemma}
\begin{proof}
Splitting by the least significant bit gives
\[
 F(2u)=(1+c)F(u),\qquad F(2u+1)=F(u+1)+cF(u).
\]
Induct on $a+b$. The cases $b=0$ and $a=b$ are equalities. For two even arguments multiply the smaller inequality by $1+c$. For $(a,b)=(2u+1,2v)$ combine the inequalities for $(u+1,v)$ and $(u,v)$ with coefficients $1,c$. For $(2u,2v+1)$ use $(u,v+1)$ and $(u,v)$. Finally, if $(a,b)=(2u+1,2v+1)$ with $u>v$, use $(u+1,v)$ and $(u,v+1)$. The excess over the required right side is at least $c(c-1)(F(v+1)-F(v))\ge0$.
\end{proof}
The lemma is also a consequence of the face-isoperimetric theorem of Bollob\'as and Radcliffe~\cite{BR}. Weight a face of dimension $k$ by $(c-1)^k$. Grouping faces by largest vertex gives $F(n)$ for an initial segment of size $n$. Nesting initial segments of sizes $a,b$ on adjacent layers gives $F(a)+cF(b)$ including the crossing faces.

\begin{proof}[Proof of \eqref{eq:mass}]
Follow the row-decoding tree of~\cite[\S3]{GGR}. After a prefix has made errors in $e\le w$ columns, erase those columns and put $D=d-e$. A choice of the next row making $a_i$ new errors must have $a_i\le D-g$. There are at most $L$ choices, since the original row distance is at most $e+a_i$. Two different choices differ in at least $D$ unerased columns, so $a_i+a_j\ge D$.

Assign $n=\floor{D/g}$ to the node and $n_i=\floor{(D-a_i)/g}$ to its children. Then $1\le n_i\le n$ and $n_i+n_j\le n$. Order the children by decreasing parameter. With at least two children we obtain
\[
 \sum_i F(n_i)\le F(n_1)+cF(n_2)\le F(n_1+n_2)\le F(n).
\]
The unary case follows from monotonicity. Summing to the leaves proves the weighted inequality.

For $p=\log_2 L$, the potential $n^p$ also bounds the sum over children. If $n_1\le n/2$, use $L(n/2)^p=n^p$. Otherwise the sum is at most $(n-x)^p+cx^p$ with $x=n-n_1$. By convexity on $[0,n/2]$ the maximum is $n^p$. The abstract tree splitting each $n\ge2$ into one $\ceil{n/2}$ and $c$ copies of $\floor{n/2}$ has exactly $F(n)$ leaves by the recurrence. Applying the power bound to this tree proves $F(n)\le n^p$.
\end{proof}

\sect{Which tree bounds can codes attain?}\label{sec:sharp}
Consider a fixed nonempty list. An active row takes at least two distinct values on the list. Partition the list into blocks by the word in this row. A block with row error set $A$ has parameter $n_A=\floor{(d-|A|)/g}$. Puncture $A$ and omit the fixed row. Remaining words have distance at least $d-|A|$, error budget $w-|A|$, and the same gap $g$. Puncturing is injective since $|A|<d$. Completing any center on $A$ proves that the scalar list bound remains $L$. Thus the block has size at most $F_L(n_A)$, including when it is the only surviving block.

\lead{The first two levels}
If $t=2$, every active row partitions the list into singletons. This also follows from the row-disagreement argument in Srivastava~\cite[proof of Lemma~6.2.3]{Srivastava}. If $L=2$, take two words at distance $d$. Form $m=\min(2^B,t)$ different arrays by choosing one of those words in every row. In the $d$ differing coordinates, assign $g$ disjoint positions to each array and copy its columns into the center there. Use the common value outside these $d$ positions. Each array has at most $d-g$ errors. The bounds $L^B$ and $F_2(t)=t$ give equality for every code.

\lead{A construction for arbitrary alphabets of sufficient size}
We will use the following convention twice. A row type consists of a family of supports relative to its all-zero center. A word is zero off its support and carries a different nonzero symbol for each choice of word on its support. Thus the distance between two words of the same type is the size of the union of their supports. Give different types disjoint copies of the alphabet, including the zero symbol, and pad with type-specific zeros to length greater than $2w$. The union of all types is a single code. A scalar ball can meet only one type. If each type consists of $L$ words of weight at most $w$, the scalar maximum is exactly $L$.

Write $d=tg+r$ with $0\le r<g$. Choose disjoint $g$-sets $S_1,\dots,S_{t-1}$ with union $S$. For each row type $i$, use the supports
\[
 S_i,\qquad (S\setminus S_i)\cup Z_{ij}\quad(1\le j\le L-1),
\]
where all private sets $Z_{ij}$ have size $g+r$ and are disjoint from each other and from $S$. The first support has union size $d$ with each alternative. Two alternatives within a row have union size $d+r$. With one row per type, choosing the first option everywhere or changing one row gives $1+(t-1)(L-1)$ candidates. For $t=3$ this is $2L-1=F_L(3)$.

\lead{A constraint involving three row values}
Suppose a block with error set $A$, $|A|=a$, meets three values of a second row with error sets $E_i$ of sizes $e_i$, $1\le i\le3$. Write $u_i=d-|A\cup E_i|$. Since $|E_i\cup E_j|\ge d$ for $i\ne j$, inclusion-exclusion gives
\begin{equation}\label{eq:three}
 a\ge\sum_i |A\cap E_i|-\sum_{i<j}|E_i\cap E_j|
 \ge 3a-\sum_i e_i+\sum_i u_i .
\end{equation}

\subpage{A strict gap and a sharp leading coefficient}
\begin{proposition}\label{prop:gap}
If $L\ge3$ and $t\ge4$, then $L_B<F_L(t)$ for every width.
\end{proposition}
\begin{proof}
Induct on $t$ with $d$ a distance lower bound and $L$ a scalar upper bound. If equality holds, put any active row first. Equality at every step of the tree bound forces exactly $L$ blocks, each of size $F_L(n_i)$, with $n_1+n_2=t$ and $n_2=\cdots=n_L$ in decreasing order. Indeed $F_L$ is strictly increasing and positive on positive integers. All $n_i<t$. Puncturing and applying induction rules out $n_i\ge4$. Thus $t\le6$. For $t=4$ the split $(3,1,\ldots,1)$ gives at most $3L-2<L^2$. The only remaining profiles for $t=4,5,6$, respectively, are
\[
 (2,2,\ldots,2),\qquad(3,2,\ldots,2),\qquad(3,3,\ldots,3).
\]

Take a block with maximum error-set size $a$ over all active rows. It has at least $L$ candidates, so some other row splits it. Within this block the same equality argument uses all $L$ values of that row. They exhaust its global values. In~\eqref{eq:three} all $e_i\le a$, so each of the three $e_i$ is at least $\sum_i u_i$. For $t=4,5$ choose the triple to include a value with global parameter $\ceil{t/2}$. Its error-set size is less than $3g$, while $\sum_i u_i\ge3g$. For $t=6$ the local split at parameter three has profile $(2,1,\ldots,1)$. Choose a triple containing the local parameter-two value. Then $\sum_i u_i\ge4g$, while all $e_i<4g$.
\end{proof}

\begin{theorem}\label{th:four}
Let $A_4(L)$ be the maximum of $L_B$ over all finite codes and widths with $t=4$ and $L_1=L\ge3$. Then
\[
 \floor{(L+1)^2/4}\ \le A_4(L)\ \le\ \floor{(L+4)^2/4}.
\]
\end{theorem}
\begin{proof}[Lower bound]
Use the row-type convention of Section~\ref{sec:sharp}. Take $r+m=L+1$ with $r,m$ as equal as possible. Choose $r$ disjoint pairs $A_i$ of coordinates. In type $i$ take the $r-1$ pairs $A_j$ for $j\ne i$ and the $m$ triples $A_i\cup\{z_{ik}\}$ with distinct private coordinates. The minimum distance is four and $w=3$. For each $i,k$ use that triple in row $i$ and the pair $A_i$ everywhere else. These $rm$ arrays each have three bad columns.
\end{proof}

\subpage{Two row partitions and their intersections}
\begin{proof}[Upper bound in Theorem~\ref{th:four}]
Write $P=|\LL_B(Y)|$. If an active row has a block of parameter three, its other blocks have parameter at most one. Thus $P\le(2L-1)+(L-1)=3L-2\le(L+4)^2/4$. Otherwise every block of an active row has parameter at most two. Within each such block every other row is constant or injective by Section~\ref{sec:sharp}.

Assume $P>L$. Among the active rows take one containing a block of maximum cardinality $M$. We have $M\ge2$. Choose a second row splitting that block. It uses $M$ distinct values there. Any two blocks from the two partitions meeting in at least two candidates must coincide, since each row is constant on the other's block. Delete the $c$ coincident blocks. They contain at most $cM$ candidates and $c+M\le L$.

Construct a bipartite graph on the remaining blocks with one edge per candidate. It is simple and has at most $2(L-c)$ vertices. Every nonempty subgraph has a vertex of degree at most two. Indeed, suppose its minimum degree were at least three. Each vertex represents a repeated word with error set of size at most $2w-d=d-2g<3g$. To see this, the two candidate arrays sharing that word have error sets with union of size at least $d$, and both sets contain the row errors. Now take a largest error set $A$ in the subgraph and any three neighbors. In~\eqref{eq:three}, $e_i\le a$ and $u_i\ge g$, forcing $a\ge3g$.

Successive deletion of vertices of degree at most two bounds the number of edges by $4(L-c)$. Consequently
\[
 P\le cM+4(L-c)\le(c+4)(L-c)\le (L+4)^2/4. \qedhere
\]
\end{proof}

\lead{What the tree misses}
A branch in one row can be inexpensive in isolation and incompatible with many branches of another row. The graph argument charges the coincident blocks separately. The lower construction realizes the quadratic contribution by letting each large block split in its own row. Neither argument restricts the width or fixes the alphabet size.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Regime & Abstract tree & Largest list across codes and widths\\
\midrule
$L=2$ & $t$ & $t$\\
$t=2$ & $L$ & $L$\\
$t=3$ & $2L-1$ & $2L-1$\\
$t=4$, $L\ge3$ & $L^2$ & $L^2/4+O(L)$\\
\bottomrule
\end{tabular}
\end{center}
For $t=4$, the leading coefficient is exact as $L$ grows. The finite bounds need not coincide. For larger $t$, the next result gives a uniform proportional gap at every fixed $L\ge3$.

\subpage{A uniform loss for every larger parameter}\label{sec:envelope}
The three small cases in Proposition~\ref{prop:gap} also give a proportional improvement when $L$ is fixed. We record the explicit recursion since a strict inequality by itself does not give an asymptotic gap.

\begin{corollary}\label{cor:refine}
Take $L\ge3$, $c=L-1$, and $F=F_L$. Define
\[
 G(n)=
 \begin{cases}
 F(n)&0\le n\le3,\\
 F(n)-1&4\le n\le6,\\
 G(\ceil{n/2})+cG(\floor{n/2})&n\ge7.
 \end{cases}
\]
For all $t\ge4$,
\[
 L_B\le G(t)\le \left(1-\frac1{F(7)}\right)F(t).
\]
In particular $G(2^k)=L^k-L^{k-2}$ for $k\ge2$.
\end{corollary}
\begin{proof}
The sequence is increasing by the initial values and the recurrence, comparing consecutive even and odd arguments. We claim that for $a\ge b\ge0$ with $n=a+b\ge7$,
\[
 G(n)\ge G(a)+cG(b).
\]
For transparency, the rows below give $(G(n)-G(n-b)-cG(b))/c$ for successive $b=1,\ldots,\floor{n/2}$. Put $x=c-1$, $y=c^2-2$, $z=c^2-c-1$ and $v=c^2-1$. All are nonnegative for $c\ge2$.
\begin{center}
\begin{tabular}{@{}crrrrrr@{}}
\toprule
$n\backslash b$&1&2&3&4&5&6\\ \midrule
7 &$x$&$x$&0\\
8 &$y$&$y$&$y$&0\\
9 &0&$z$&$z$&0\\
10&$x$&0&$z$&0&0\\
11&$x$&$x$&0&0&0\\
12&$v$&$v$&$v$&1&$cx$&0\\
13&$x$&$v$&$v$&$c$&1&0\\\bottomrule
\end{tabular}
\end{center}
For $n\ge14$ use the parity induction of Lemma~\ref{lem:split}. On the left the recurrence is exact. On the right $G(2u)\le(1+c)G(u)$ and $G(2u+1)\le G(u+1)+cG(u)$ suffice. Every smaller sum in that induction is at least seven. This proves the claim.

For $t\le6$ the list bound follows from Theorem~\ref{th:main} and Proposition~\ref{prop:gap}. Otherwise put an active row first, or stop if there is none. Each block has smaller parameter and contributes at most $G(n_i)$. Increase $n_1$ to $t-n_2$ if necessary and apply the claim. Finally $F(n)-G(n)=1$ on $4\le n\le7$. For $n\ge8$ both children have parameter at least four and the two functions follow the same positive recurrence. This proves the ratio and the formula for powers of two.
\end{proof}

\sect{Linear codes at the first growth threshold}\label{sec:plane}
Let $C=\ker H\subseteq\F^N$ have minimum distance $d=3g$ and set $w=2g$. Take $H$ of full row rank. Write
\[
 M_q=\binom{q+1}{2},\qquad U=\im(HY^{\mathsf T}),\qquad P=|\LL_B(Y)|.
\]
A \emph{low representative} of a syndrome $s$ is a vector $e_s$ with $He_s=s$ and $\wt(e_s)\le g$. There is at most one since $2g<d$. A plane is a two-dimensional subspace. Call it \emph{complete} if all its $q+1$ directions have representatives of weight $g$ on pairwise disjoint supports. Scaling the syndrome scales its unique low representative.

\begin{theorem}[Classification at the threshold]\label{th:plane}
If $P>L$, then $U$ is a complete plane and $P=M_q$. Conversely, a center whose syndrome space is a complete plane has exactly $M_q$ candidates. Thus for every $B\ge2$,
\[
 L_B=
 \begin{cases}
 M_q &\text{if a complete plane exists and }L<M_q,\\
 L   &\text{otherwise}.
 \end{cases}
\]
\end{theorem}

\lead{Candidates as linear sections}
Each candidate corresponds to a linear map
\[
 A:U\longrightarrow\F^N,\qquad HA(s)=s,\qquad
 E_A=\bigcup_{s\in U}\supp A(s),\qquad |E_A|\le2g.
\]
Indeed, for $X\in\LL_B(Y)$, put $D=(Y-X)^{\mathsf T}$. If $HY^{\mathsf T}v=0$, then $Dv\in C$ has weight at most $2g$ and vanishes. Hence $D$ factors uniquely as $A(HY^{\mathsf T})$. Conversely, such a section gives the error matrix by this formula. In particular the images of the row syndromes determine the section. Every section is injective, and two distinct sections have $|E_A\cup E_{A'}|\ge3g$, hence $|E_A\cap E_{A'}|\le g$.

\lead{A low representative in each direction}
Suppose $P>L$. The dimension $h$ of $U$ is at least two, since otherwise one syndrome value determines a section. For each nonzero $s\in U$, at most $L$ vectors of weight at most $2g$ have syndrome $s$. This follows by subtracting them from a fixed word of syndrome $s$. Two sections must agree at $s$. Their common value lies in the support intersection and gives $e_s$. Set $e_0=0$. For every section and every $s$,
\begin{equation}\label{eq:full}
 A(s)\ne e_s \quad\Longrightarrow\quad
 \wt(e_s)=g,\quad \supp A(s)=E_A,\quad |E_A|=2g,\quad
 E_A\cap\supp e_s=\varnothing .
\end{equation}
Indeed $A(s)-e_s$ is then a nonzero codeword of weight at most $3g$.

\subpage{Why two dimensions are forced}
\begin{proof}[Completion of the proof of Theorem~\ref{th:plane}]
Suppose first that $P>L$. Let $s,u$ be independent, spanning a plane $V\subseteq U$. If $|\supp e_s\cup\supp e_u|<2g$, then
\[
 e_{\alpha s+\beta u}=\alpha e_s+\beta e_u\qquad(\alpha,\beta\in\F).
\]
The difference has zero syndrome and weight less than $3g$. Every section $A$ agrees with this linear map on $V$. In fact, $A|_V$ has rank two, so two independent coordinate functionals of $A|_V$ vanish on distinct lines. On either line the image misses an active coordinate and therefore equals the low representative by~\eqref{eq:full}. The lines span $V$.

If any nonzero $s$ had $\wt(e_s)<g$, applying this argument to every plane through $s$ would make all sections equal. Thus every nonzero low representative has weight $g$. If the supports for independent $s,u$ intersected, all sections would agree on their span. Their common support on this span would have size at most $g$, by intersecting two distinct sections. Both supports would then be identical. A nontrivial linear combination cancelling one coordinate would give a nonzero syndrome with representative of weight less than $g$. This is impossible. Hence distinct directions give disjoint $g$-sets.

Fix a section and take $h$ independent coordinate functionals of it. On the basis of $U$ dual to these functionals, each basis vector has image missing at least one active coordinate, since $h\ge2$. Each such image equals its low representative. The $h$ images have disjoint supports of size $g$, so $hg\le2g$. This proves $h=2$ and completeness.

Now consider any complete plane $U$, with no assumption on $P$. Each pair of directions yields a section by mapping a representative of each to its low representative and extending linearly. Its support is exactly the union of the two blocks. Conversely, the two independent coordinate functionals used above recover such a pair for every section. Distinct pairs have distinct unions. Thus $P=M_q$. Any plane occurs as a syndrome space at width two by taking preimages of a basis, and extra zero rows preserve it. Copying scalar lists proves the formula for $L_B$.
\end{proof}

\lead{A code-intrinsic description}
Let $\HH_q$ be the $[q+1,q-1,3]_q$ Hamming code with check columns representing all directions in $\F^2$. Let $\HH_{q,g}$ repeat every coordinate $g$ times. A complete plane exists exactly when $C$ contains a copy of $\HH_{q,g}$ up to a coordinate permutation, nonzero coordinate scalings and padding by zeros. Indeed, linear relations among the $q+1$ directions give codewords on the corresponding disjoint blocks. Conversely, the block vectors of a copy satisfy those same syndrome relations. Two block syndromes must be independent, since otherwise a nonzero codeword would use at most $2g$ positions. The relations then identify the plane and all its directions.

\subpage{The scalar list of a repeated Hamming code}
Repeating each symbol preserves the obvious block-constant centers. An arbitrary received word can also use several different symbols within a block. This makes exactly one difference to the answer.
\begin{lemma}\label{lem:repeat}
At radius $2g$ the scalar maximum of $\HH_{q,g}$ equals
\[
 m_{q,g}=1+\binom q2+\ind_{\{q=3,\ 2\mid g\}}.
\]
\end{lemma}
\begin{proof}
Write $m_0=1+\binom q2$. In $\HH_q$ every nonzero syndrome has a unique weight-one representative, on a coordinate $j$. Each pair avoiding $j$ gives a unique weight-two representative with both coefficients nonzero. No other errors of weight at most two occur. Repeating the received word shows that $m_0$ is attainable. For $q=2$ the code has only two words.

For $q\ge3$, take a list of $m$ repeated words and view the candidates before repetition. In each coordinate take a most frequent symbol among them to obtain $z\in\F^{q+1}$. The sum of distances to $z$ is at most $2m$, by comparing each chosen symbol with each received symbol in its block and averaging. If $z$ is a codeword then $3(m-1)\le2m$, giving $m\le3$. Otherwise at most one word is at distance one, at most $m_0-1$ are at distance two and all others are at distance at least three. Hence $m\le m_0+1$.

Equality requires all the close words and one word $v$ at distance three. Every repeated candidate then has distance exactly $2g$ from the received word, and every received symbol is a most frequent symbol in its block. At $j$ at most two candidates differ from $z$. At each $i\ne j$ the $q-1$ distance-two words differing there have distinct values there, by distance three. Thus each alternative symbol occurs at most twice even with $v$. For $q\ge4$, at least $m-q>2$ candidates retain $z_i$ at each $i\ne j$, and $z_j$ is also the unique mode. A block-constant center cannot include $v$.

Let $q=3$, $m=5$. The support of $v-z$ contains $j$. Otherwise at any other coordinate $v$ would have to differ from both noncentral values of the two distance-two words using that coordinate, by distance three. Write the support as $\{j,a,b\}$ and the last coordinate as $c$. At $j,c$ the modes are strict. At $a,b$ only $z$ and the corresponding symbol of $v$ can be modes. At $a$, $v$ differs from the word supported relative to $z$ on $\{a,b\}$ and so agrees with the one on $\{a,c\}$. If the fractions of $v$-symbols in blocks $a,b$ are $x,y$, the distance-one word and the word for $\{a,c\}$ give $1+x+y=2$ and $2-x+y=2$. Thus $x=y=1/2$.

For even $g$, use check columns $(1,0),(0,1),(1,1),(1,2)$ and split each block equally between the symbols of $1000$ and $1210$. The words $0000,1120,1202,1011,2210$ all have repeated distance $2g$ from this center.
\end{proof}

\subpage{All attainable pairs}\label{sec:pairs}
\begin{theorem}\label{th:pairs}
Fix a prime power $q$, $g\ge1$ and $B\ge2$. Allow the length and dimension of a linear code of distance $3g$ to vary. At radius $2g$, the attainable pairs $(L_1,L_B)$ are exactly
\[
 \begin{array}{ll}
 (L,\max\{L,3\}) & L\ge\min(q,3),\\[2pt]
 (L,M_q) & m_{q,g}\le L<M_q .
 \end{array}
\]
The two lines may overlap. The largest possible increase is
$q-1-\ind_{\{q=3,\ 2\mid g\}}$.
\end{theorem}
\begin{proof}
A word of weight $3g$ spans a scaled repetition code on its support. For the length-$3g$ repetition code, a candidate is a column occurring at least $g$ times, so the scalar and interleaved maxima are $\min(q,3)$ and $\min(q^B,3)=3$. This gives necessary lower bounds. In case of growth, Theorem~\ref{th:plane} and the embedded copy of $\HH_{q,g}$ give $L_B=M_q$ and $L\ge m_{q,g}$ by Lemma~\ref{lem:repeat}.

To realize prescribed scalar maxima, we need an auxiliary code whose scalar and interleaved maxima both equal $L$. Use the $q$-ary single-parity-check code of length $L$, repeating each coordinate $2g$ times. The resulting code has distance $4g$. In any interleaved list with at least two candidates, each candidate has exactly $2g$ errors, and these error sets are pairwise disjoint. Thus there are at most $L$ candidates. A scalar center obtained by repeating a word with nonzero parity has $L$ candidates, one correction per block.

For two summands of distance at least $3g$, at radius $2g$ the list maximum of their direct sum is the larger of the two maxima, at every width. Indeed, if the candidate projections on a summand vary, each candidate must spend at least $g$ errors there by comparison with a different projection. Variation in both would force exactly $g$ errors in each, too few to accommodate even two words of distance $3g$. The reverse bound follows by fixing the other summand.

Take the direct sum with the repetition code for the first line, or with $\HH_{q,g}$ for the second. Both have distance exactly $3g$. The maximum increase follows by taking $L=m_{q,g}$.
\end{proof}
\lead{Examples}
For $q=2$ the only strict increase is $2\to3$. For $q=3$ and odd $g$ the strict increases are $4\to6$ and $5\to6$. For even $g$ only $5\to6$ remains. Over $\mathbb F_5$ the first possible increase is $11\to15$.

\sect{How many full list calls are needed?}\label{sec:algorithm}
We retain the received array. A full scalar call returns all words within distance $w$ of a given scalar center. An errors-and-erasures call with $e$ erasures and radius $u$ returns the unique word within distance $u$ on the visible positions, or reports failure, under $2u+e<d$. We count these two operations separately.
\begin{theorem}\label{th:generalalg}
For arbitrary $C$ with $L\ge2$, deterministic list decoding at width $B$ uses at most
\[
 K=\frac{F_L(t)-1}{L-1}
 \quad\text{full calls and}\quad B(1+LK)
 \quad\text{errors-and-erasures calls}.
\]
In particular one full call suffices for $w<2d/3$.
\end{theorem}
\begin{proof}
Work at a prefix with $e$ columns already in error and put $D=d-e$. When $D<2g$, decode each remaining row with those erasures and radius $D-g$. The uniqueness condition holds. Reject if any call fails. Otherwise check the error union before output.

When $D\ge2g$, try each remaining row with the same erasures and radius $g-1$. A successful return forces that word, since any other choice makes at least $D-g+1$ new errors. If every call succeeds, check the assembled array. Otherwise take the first failing row and run one full list call on its original received word. Discard choices with more than $D-g$ new errors. For each survivor, fix that row only, add its errors to the erasure set and recurse. All feasible choices survive and each final output is checked.

Every full call has parameter $n=\floor{D/g}\ge2$. Each child has parameter at most $n-1$ because the bounded-distance test failed. Fill missing branches up to $L$ with dummy leaves of parameter one. The pairwise constraints still hold. Thus at most $F_L(t)$ leaves occur, while $k$ full calls give exactly $1+(L-1)k$ leaves and $1+Lk$ nodes in the padded tree. Each node needs at most $B$ bounded-distance calls.
\end{proof}

\lead{What is counted}
Caching full lists also bounds the number of full calls by $B$. Reading and checking the array and writing the output have their own costs. The count assumes the stated errors-and-erasures interface. The row-by-row algorithm of~\cite[Claim~3.8]{GGR} uses $B$ full calls without that extra interface. The strict bound on actual lists in Proposition~\ref{prop:gap} cannot simply be substituted for the leaf count, since dummy leaves need not correspond to real candidates.

\subpage{One full call at the linear threshold}
\begin{theorem}\label{th:algorithm}
For a linear code at $d=3g$, $w=2g$, at most one full scalar call and $B+8BL$ errors-and-erasures calls suffice. Auxiliary work is polynomial in the input size and $L$, assuming efficient field arithmetic and polynomial-delay enumeration of distinct field elements.
\end{theorem}
\begin{proof}
Query a syndrome $s$ using a row combination $y_s$ of $Y$ with $Hy_s=s$. Subtract each returned word from $y_s$ to obtain an error. A radius-$g$ call tests for the unique low representative.

\emph{Heavy errors.} If a full call returns an error of weight $e>g$, its support lies in the error set of every candidate inducing that error. Erase the support and decode each row to radius $2g-e$. The answer is unique since $2(2g-e)+e<3g$. Recheck the array and the prescribed error. Thus a failed low test lets us finish with a full call at that center and at most $BL$ bounded calls.

\emph{Choosing the syndrome.} Test the original rows for low representatives, stopping at the first failure as above. Suppose there is no pair of disjoint weight-$g$ representatives. If all weights are smaller than $g$, \eqref{eq:full} forces every row to be low. Otherwise use a full call on a row with representative of weight $g$. Complete the heavy branches. On the low branch every other row must also be low. A heavy image would occupy the entire error set and be disjoint from its own weight-$g$ representative by~\eqref{eq:full}, giving a forbidden pair. Check the resulting all-low array.

\emph{A disjoint pair.} Disjoint weight-$g$ representatives have independent syndromes $s,t$, since a dependence would give a codeword of weight at most $2g$. Scan $t,s$ and then $s+at$ for $a\ne0$, generating directions on demand. Stop at the first failed low test. Each new low solution differs from the combination of the initial pair, whose weight is $2g$. Their difference is a codeword, forcing equality at weight $3g$. Comparing two further solutions with the representative of $t$ in the same way proves pairwise disjointness.

If all directions succeed, restrict a candidate section to this plane. As in Theorem~\ref{th:plane}, two independent coordinate functionals recover two low images whose blocks exhaust the $2g$ errors. For each ordered pair of blocks erase their union and decode every row at radius zero. Recheck the array and remove duplicates.

After $m$ successes the syndrome $t$ has at least $1+\binom{m-1}{2}$ errors of weight at most $2g$, one low and one on each pair of other blocks. Thus $m+1\le3L$ and $m^2\le5L$, even counting diagonal pairs. Beyond the initial $B$ tests the scan costs at most $3L$ calls, followed by at most $BL$ on failure or $5BL$ on success. The remaining operations are row combinations, support tests and finite list comparisons.
\end{proof}

\sect{Discussion}
\lead{Field size}
Kong, Wang, Roth and Tamo~\cite[Prop.~IV.1]{KWRT} show that $q>\binom{L+1}{2}$ ensures that interleaving preserves a scalar list bound for linear codes. At $w=2d/3$, Theorem~\ref{th:pairs} instead gives the exact range of possible strict growth. For comparison, away from the threshold the following elementary sufficient condition uses the distance gap.
\begin{proposition}
For any linear code with $w<d$, if $2q(d-w)>(L+1)w$, then $L_B=L$.
\end{proposition}
\begin{proof}
Fix $L+1$ candidates at a common center. Every scalar row combination identifies two of them, $X$ and $X'$, since the projected list has size at most $L$. Their projected errors lie in $E_X\cap E_{X'}$. As $|E_X\cup E_{X'}|\ge d$, each loses at least $d-w$ error columns. A uniform row combination kills each nonzero column with probability $1/q$. Counting losses over all $L+1$ candidates gives $2(d-w)\le (L+1)w/q$, a contradiction. Copying a scalar list gives the reverse bound.
\end{proof}
\lead{Open questions}
The next quantitative problem is to close the linear gap between the two finite bounds in Theorem~\ref{th:four}. For larger $t$, even the leading order of the maximum as $L$ grows is uncertain. The one-call result retains the received array. It does not imply that a single row projection preserves every agreement set.

\lead{Provenance}
Yanzhao Wang directed the research. OpenAI Codex developed the arguments, searched the literature and wrote the manuscript and the \href{https://github.com/ECUsam/interleaved-list-growth/tree/29ec35580b68855d9ac16d3f263baa7c40463142}{Lean 4 proofs}. No part has been checked and understood by a human. Lean checks the finite bounds, constructions, classification, decoder outputs and query counts. The asymptotic deductions and auxiliary running time are argued on paper.

\end{document}